\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\newcommand{\Prob}{\mathbb P}

\title[Weak Bounds for Higher Riesz Vectors]{Weak Endpoint Lower Bounds for Higher Riesz Vectors}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{Primary 42B20. Secondary 42B25}
\keywords{higher Riesz transform, spherical harmonics, weak type, dimension dependence}
\hypersetup{pdftitle={Weak Endpoint Lower Bounds for Higher Riesz Vectors},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For the degree-$k$ orthogonal harmonic vector normalized as in Kucharski, Wr\'obel and Zienkiewicz, we prove an $L^1$ to weak $L^1$ norm lower bound of $2\Gamma((d+k)/2)/(d\Gamma(d/2)\Gamma(k/2))$ in dimension $d\ge\max(2,k)$. Thus dimension-free input bounds fail for fixed $k\ge3$, both without truncation and for common or separate maximal truncations. For scalar harmonics of supremum norm one the largest point-mass lower bound has order $d^{(k-3)/2}$ for fixed $k$.
Every dimension-uniform strong $L^p$ bound for the orthogonal vector grows at least as $c_k(p-1)^{-k/2}$ as $p\downarrow1$.
\end{abstract}
\maketitle
\section{Introduction}

Kucharski, Wr\'obel and Zienkiewicz \cite[Corollary 1.3]{KWZ} obtained dimension-free $L^p$ bounds for the maximal vector of higher Riesz transforms associated with a normalized orthogonal basis of spherical harmonics, for fixed degree and $1<p<\infty$. Their Theorems 1.1 and 1.2 also compare maximal transforms with the corresponding untruncated transforms. We ask whether the input-norm estimate has a dimension-free weak $(1,1)$ analogue. The choice of normalization is essential.

Let $1\le k\le d$, $d\ge2$, and let $\mathcal H_k$ consist of the restrictions to $S^{d-1}$ of real harmonic homogeneous polynomials of degree $k$. Write $S_d=2\pi^{d/2}/\Gamma(d/2)$ for the surface area of $S^{d-1}$ and $d\nu=d\sigma/S_d$ for probability measure. Set $n=\dim\mathcal H_k$. Following \cite{KWZ}, take an orthogonal basis $Y_1,\ldots,Y_n$ with
\[
 \int_{S^{d-1}}Y_j^2\,d\nu=1/n.
\]
For $P\in\mathcal H_k$ let
\[
 K_P(x)=c_{d,k}|x|^{-d}P(x/|x|),\qquad
 c_{d,k}=\frac{\Gamma((d+k)/2)}{\pi^{d/2}\Gamma(k/2)} .
\]
Write $R_{P,\eps}f(x)=\int_{|z|>\eps}K_P(z)f(x-z)\,dz$ and denote the principal value by $R_P$. For a finite list $\mathcal P=(P_j)$ consider
\begin{align*}
 V_{\mathcal P}f&=\left(\sum_j|R_{P_j}f|^2\right)^{1/2},\\
 M_{\mathcal P}f&=\sup_{\eps>0}\left(\sum_j|R_{P_j,\eps}f|^2\right)^{1/2},\qquad
 M_{\mathcal P}^{\rm sep}f=\left(\sum_j\sup_{\eps>0}|R_{P_j,\eps}f|^2\right)^{1/2}.
\end{align*}
For each of these three operators define the weak constant on test functions by
\[
 [T]_1=\sup\bigl\{\lambda|\{x:|Tf(x)|>\lambda\}|:
 f\in C_c^\infty(\R^d),\ \|f\|_1=1,\ \lambda>0\bigr\}.
\]
On this class the principal value exists pointwise. Indeed the integral of $P$ over the sphere vanishes by harmonicity and the mean value property at the origin. On $\eps<|z|<1$ we may therefore subtract $f(x)$ from $f(x-z)$. The resulting integrand is bounded by a constant times $|z|^{1-d}$, which is locally integrable. Any weak bound on all of $L^1$ must in particular dominate $[T]_1$.

\begin{theorem}\label{main}
For $\mathcal Y=(Y_j)_{j=1}^n$ we have $\|V_{\mathcal Y}f\|_2=\|f\|_2$ for every $f\in L^2(\R^d)$, while
\[
 [M_{\mathcal Y}^{\rm sep}]_1\ge[M_{\mathcal Y}]_1\ge[V_{\mathcal Y}]_1
 \ge D_{d,k}:=\frac{2\Gamma((d+k)/2)}{d\Gamma(d/2)\Gamma(k/2)} .
\]
For fixed $k$, $D_{d,k}\sim 2^{1-k/2}d^{k/2-1}/\Gamma(k/2)$.
\end{theorem}
The obstruction grows for every fixed $k\ge3$. It leaves open the behavior for $k=2$ and gives no weak comparison with the norm of the principal value vector on the right. Proposition~\ref{prop:strong-p} also gives a necessary growth rate of $(p-1)^{-k/2}$ for the dimension-uniform strong bounds as $p\downarrow1$.

\section{The physical kernel and the multiplier}
The classical homogeneous Fourier formula \cite{St,KWZ} gives multiplier $(-i)^k P(\xi/|\xi|)$ for $R_P$ with exponential $e^{-ix\cdot\xi}$. Using the exponential $e^{-2\pi ix\cdot\xi}$ instead replaces $\xi$ by $2\pi\xi$ in the multiplier. The quotient $(2\pi\xi)/|2\pi\xi|$ equals $\xi/|\xi|$, so the multiplier is unchanged.

Orthogonal changes of coordinates preserve the inner product on $\mathcal H_k$, and the normalized basis vectors have equal length. For each rotation $O$ there is consequently an orthogonal matrix $U_O$ satisfying
\[
 (Y_1(O\omega),\ldots,Y_n(O\omega))^{\mathsf T}
 =U_O(Y_1(\omega),\ldots,Y_n(\omega))^{\mathsf T}.
\]
Taking squared lengths and using transitivity on $S^{d-1}$ shows that $\sum_jY_j(\omega)^2$ is constant. Integrating its constant value against $\nu$ gives
\begin{equation}\label{addition}
 \sum_jY_j(\omega)^2=1 .
\end{equation}
In the first Fourier convention Plancherel gives
\[
 \|V_{\mathcal Y}f\|_2^2
 =(2\pi)^{-d}\int_{\R^d}|\wh f(\xi)|^2
 \sum_j |Y_j(\xi/|\xi|)|^2\,d\xi
 =\|f\|_2^2 .
\] On the physical side the same identity gives vector kernel length $c_{d,k}|x|^{-d}$, with a dimension-dependent coefficient.

Point-mass tests are classical in limiting weak type theory, including the scalar results discussed by Ding and Lai \cite{DL}. We give the precise lower bound needed here directly so that the same test applies to either truncation convention.
\begin{lemma}\label{test}
Put $F(\omega)=(\sum_j P_j(\omega)^2)^{1/2}$. For each of the three operators associated with $\mathcal P$,
\[
 [T]_1\ge D_{d,k}\int F\,d\nu .
\]
The right side is exactly the weak $L^1$ quasi-norm of the vector kernel length.
\end{lemma}
\begin{proof}
Write $K=(K_{P_j})_j$. In direction $\omega$, the inequality $|K(r\omega)|_2>\lambda$ means $r^d<c_{d,k}F(\omega)/\lambda$. Integrating $r^{d-1}$ over this range gives
\[
 \lambda|\{|K|_2>\lambda\}|=\frac{c_{d,k}S_d}{d}\int F\,d\nu .
\]
To realize the lower bound on functions, choose nonnegative $\varphi\in C_c^\infty$ supported in the unit ball with integral one. Put $f_\eta(y)=\eta^{-d}\varphi(y/\eta)$. For $x\ne0$ and $\eta<|x|/2$, every point of the support satisfies $|x-y|>|x|/2$. With $z=x-y$, the restriction $|z|>|x|/2$ in $R_{P_j,|x|/2}f_\eta(x)$ therefore omits no point of the support. Hence the principal integral and the common truncation at $|x|/2$ both give the ordinary convolution at $x$. To pass to the limit, use positivity and unit mass to get
\[
 |(K*f_\eta)(x)-K(x)|_2\le
 \sup_{|y|\le\eta}|K(x-y)-K(x)|_2\longrightarrow0.
\]
Continuity away from zero suffices for this limit at each fixed $x\ne0$. Each of the three outputs dominates $|(K*f_\eta)(x)|_2$ for $\eta<|x|/2$. Thus, for any sequence $\eta_m\downarrow0$,
\[
 \ind_{\{|K|_2>\lambda\}}(x)\le\liminf_m\ind_{\{Tf_{\eta_m}>\lambda\}}(x)
 \quad\text{for almost every }x.
\]
Fatou's lemma and $\|f_{\eta_m}\|_1=1$ give
$\lambda|\{|K|_2>\lambda\}|\le\liminf_m\lambda|\{Tf_{\eta_m}>\lambda\}|\le[T]_1$.
Substituting the constants in the polar integral yields
\[
 \frac{c_{d,k}S_d}{d}
 =\frac{\Gamma((d+k)/2)}{\pi^{d/2}\Gamma(k/2)}
   \frac{2\pi^{d/2}}{d\Gamma(d/2)}=D_{d,k}.
\]
\end{proof}
Applying the lemma with \eqref{addition} proves the lower bound in Theorem~\ref{main}. The ordering follows by taking the principal value limit and then allowing independent radii. The asymptotic follows from $\Gamma(z+k/2)/\Gamma(z)\sim z^{k/2}$ at $z=d/2$.

\section{Products of distinct coordinates}
For each ordered tuple $I=(i_1,\ldots,i_k)$ of distinct indices use $P_I(\omega)=\prod_{a=1}^k\omega_{i_a}$. Its polynomial is harmonic because every second coordinate derivative vanishes. For this list,
\[
 1\ge F(\omega)^2\ge1-\binom{k}{2}\sum_i\omega_i^4 .
\]
In particular, Plancherel's theorem gives $\|V_{\mathcal P} f\|_2\le\|f\|_2$. Thus the distinct-coordinate vector is an $L^2$ contraction under the same multiplier convention as Theorem~\ref{main}.

To see the displayed bounds, observe that $F^2$ is the probability of distinct outcomes in $k$ independent draws with probabilities $\omega_i^2$. Each given pair collides with probability $\sum_i\omega_i^4$, so the union bound applies. For uniform $\omega$, set $a=\E\omega_1^4$ and $b=\E\omega_1^2\omega_2^2$. Rotation to $(\omega_1+\omega_2)/\sqrt2$ gives $4a=2a+6b$ by sign symmetry. Expanding $(\sum\omega_i^2)^2$ gives $da+d(d-1)b=1$, hence $da=3/(d+2)$. Since $F\ge F^2$, Lemma~\ref{test} yields
\[
 [T]_1\ge D_{d,k}\max\left\{0,1-\frac{3\binom{k}{2}}{d+2}\right\}.
\]
This has the same leading term for fixed degree. To compare index conventions, let $\mathcal U$ contain one copy of each unordered $k$-subset. All $k!$ permutations produce identical polynomials and therefore identical transforms at every radius. Consequently
\[
 V_{\mathcal P}f=\sqrt{k!}\,V_{\mathcal U}f,\qquad
 \|V_{\mathcal P} f\|_2=\sqrt{k!}\,\|V_{\mathcal U} f\|_2 .
\]
The pointwise factor persists if we take a supremum before or after forming the vector length. Replacing $\lambda$ by $\lambda/\sqrt{k!}$ in the weak constant gives the same factor. In particular, the ratio of the weak constant to the $L^2$ operator norm is unchanged.

\section{The normalized scalar class}
\begin{proposition}
For fixed $k\ge1$ and $d\ge\max(2,k)$,
\[
 \sup_{P\in\mathcal H_k,\ \|P\|_\infty=1}\|P\|_{L^1(\nu)}
 \asymp_k d^{-1/2}.
\]
\end{proposition}
\begin{proof}
The restriction of $P$ to a unit-speed great circle is a trigonometric polynomial of degree at most $k$. Each Fourier coefficient has modulus at most $\|P\|_\infty$, so differentiation bounds the tangential gradient by $L_k\|P\|_\infty$, where $L_k=k(k+1)$. The polar Laplacian applied to $r^kP(\omega)$ gives $-\Delta_S P=k(k+d-2)P$. Integration by parts then gives
\[
 k(k+d-2)\|P\|_2^2=\int|\nabla_S P|^2\,d\nu\le L_k^2\|P\|_\infty^2 .
\]
Use $\|P\|_1\le\|P\|_2$ for the upper estimate.

For the lower estimate put $Z=\sum_j g_jY_j$ with independent standard real Gaussian coefficients. By \eqref{addition}, $Z(\omega)$ is standard normal at each point. Thus $X=\|Z\|_1$ has $\E X=m=\sqrt{2/\pi}$ and $\E X^2\le\E\|Z\|_2^2=1$. For $E=\{X\ge m/2\}$, Cauchy--Schwarz gives
\[
 m=\E[X\ind_{E^c}]+\E[X\ind_E]\le m/2+(\E X^2)^{1/2}\Prob(E)^{1/2}
 \le m/2+\Prob(E)^{1/2}.
\]
It follows that $\Prob(E)\ge m^2/4$.

Choose a maximal chordally $\delta$-separated net with $\delta=1/(\pi L_k)$. The disjoint Euclidean balls of radius $\delta/2$ fit in the ball of radius $1+\delta/2$, so there are at most $(1+2/\delta)^d$ net points. Geodesic distance is at most $\pi/2$ times chordal distance. Applying the gradient estimate from a point of maximal modulus gives $\|Z\|_\infty\le2\max_{\rm net}|Z|$. At each net point $\theta$, the scalar variable $Z(\theta)$ has moment generating function $\E e^{vZ(\theta)}=e^{v^2/2}$. Taking $v=u>0$ in Markov's inequality gives $\Prob(Z(\theta)>u)\le e^{-u^2/2}$. Applying this also to $-Z(\theta)$ gives the two-sided Gaussian tail $2e^{-u^2/2}$. A union bound over the net, with no independence assumption between its points, gives
\[
 \Prob(\|Z\|_\infty>2u)\le2(1+2/\delta)^d e^{-u^2/2}.
\]
Take $u=C_k\sqrt d$ with $C_k$ large enough to make this smaller than $m^2/4$. The two desired events intersect, and dividing that realization by its supremum proves the claim.
\end{proof}
Consequently the largest scalar kernel weak quasi-norm in this class has order $d^{(k-3)/2}$. This proves failure of a uniform scalar family bound for $k\ge4$. The optimizing harmonics can vary with dimension. Sharpness here concerns the point-mass test alone and gives no matching upper bound for the operator norm.

\section{A strong norm consequence}
\begin{proposition}\label{prop:strong-p}
Fix $k\ge1$. For each of $T_d=V_{\mathcal Y},M_{\mathcal Y},M_{\mathcal Y}^{\rm sep}$ and $1<p\le1+1/\max(2,k)$,
\[
 \sup_{d\ge\max(2,k)}\|T_d\|_{L^p(\R^d)\to L^p(\R^d)}
 \ge c_k(p-1)^{-k/2}
\]
with $c_k>0$ independent of $p$.
\end{proposition}
\begin{proof}
For $\omega\in S^{d-1}$ let $Z_\omega(\theta)=\sum_jY_j(\omega)Y_j(\theta)$. By \eqref{addition} it equals one at $\omega$ and has modulus at most one. The preceding gradient bound gives $Z_\omega(\theta)\ge1/2$ when the angle is at most $1/(2L_k)$. Choose $R_k>2$ with $\arcsin(1/R_k)\le1/(2L_k)$.

Take $f$ to be the unit ball indicator and $v_d=S_d/d$. For $x=r\omega$, $r\ge R_k$, the directions of $x-y$ with $|y|\le1$ are within angle $\arcsin(1/r)$ of $\omega$ by the tangent line to the ball. The unit vector $Y(\omega)=(Y_j(\omega))_j$ defines a scalar projection. With $\theta_y=(x-y)/|x-y|$ the projected value is
\[
 \sum_jY_j(\omega)R_{Y_j}f(x)
 =c_{d,k}\int_{|y|\le1}|x-y|^{-d}Z_\omega(\theta_y)\,dy .
\]
The angular restriction gives $Z_\omega(\theta_y)\ge1/2$ throughout the ball. Cauchy--Schwarz bounds this projection above by the vector length, so
\[
 V_{\mathcal Y}f(x)\ge \frac{c_{d,k}}2\int_{|y|\le1}|x-y|^{-d}\,dy
 \ge\frac{c_{d,k}v_d}2r^{-d}.
\]
The last step is the subharmonic mean inequality, since $\Delta |z|^{-d}=2d|z|^{-d-2}$ off zero. Integrating in $r$ uses $\int_{R_k}^\infty r^{d-1-dp}\,dr=R_k^{-d(p-1)}/(d(p-1))$. Using $c_{d,k}v_d=D_{d,k}$ and $S_d=dv_d$ gives
\[
 \|V_{\mathcal Y}f\|_p^p\ge
 (D_{d,k}/2)^p S_d\frac{R_k^{-d(p-1)}}{d(p-1)}
 =(D_{d,k}/2)^p v_d\frac{R_k^{-d(p-1)}}{p-1}.
\]
Dividing by $\|f\|_p^p=v_d$ before taking roots yields
\[
 \|V_{\mathcal Y}\|_{p\to p}\ge\tfrac12 D_{d,k}(p-1)^{-1/p}R_k^{-d(p-1)/p}.
\]
For $1<p\le1+1/\max(2,k)$ put $u=p-1$ and take $d=\lceil1/u\rceil\ge\max(2,k)$. Then $1\le du\le1+u=p$, so $R_k^{-du/p}\ge R_k^{-1}$. Theorem~\ref{main} gives $D_{d,k}\gtrsim_k d^{k/2-1}\asymp_k u^{1-k/2}$ throughout this range, adjusting the constant for finitely many small dimensions. Also $u^{-1/p}=u^{-1}u^{u/(1+u)}$, where the last factor extends continuously to one at zero and has a positive minimum on $[0,1/2]$. Multiplying proves the claim for $V_{\mathcal Y}$. On the region $|x|\ge R_k$ the same convolution is obtained with any truncation radius smaller than $|x|-1$, giving the two maximal bounds as well.
\end{proof}

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/weak-endpoint-lower-bounds-for-higher-riesz-vectors}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.

\end{document}